\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[textwidth=155mm,textheight=232mm,centering,headheight=16pt,headsep=15pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{HTML}{193E58}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Intersection graphons and density domination},pdfauthor={N. H.}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\cP}{\mathcal P}
\newcommand{\cM}{\mathcal M}
\newcommand{\homn}{\operatorname{hom}}
\begin{document}
\begin{center}
{\color{ink}\LARGE\bfseries Intersection graphons and density domination\par}
\smallskip
{\large Complete bipartite counterexamples and a decomposition theorem\par}
\medskip
{\small N.\ H. \quad $\cdot$ \quad December 2026}
\end{center}
\begin{abstract}
We disprove Conjecture 5.4 of Stoner on the density domination exponent of complete bipartite graphs. For instance the exponent from $K_{3,3}$ to $K_{5,2}$ is at least $50/41$, exceeding the proposed $6/5$. We give a finite line graph counterexample and a general obstruction that includes the boundary where the two graphs have equal 2-density. Our method computes the first asymptotic term of every fixed graph density in an intersection model with a graphon inside each attribute. We use the coefficient to prove that, in any dominating graph, the inclusion-maximal subgraphs maximizing $e/(v-r)$ partition the edges into isomorphic pieces for every $1<r<2$. These partitions refine one another. In particular an analogous decomposition holds for maximal subgraphs of maximum 2-density.
\end{abstract}

\section{Introduction}
Write $v(F)$ and $e(F)$ for the order and size of a finite simple graph $F$. We discard isolated vertices and assume every test graph has an edge. For a symmetric measurable function $W:[0,1]^2\to[0,1]$ write
\[
 t(F,W)=\int\prod_{ij\in E(F)} W(x_i,x_j)\prod_{i\in V(F)}dx_i .
\]
On a finite host $G$ we use its adjacency step function, so that $t(F,G)=\homn(F,G)/v(G)^{v(F)}$, counting all edge-preserving maps. We use Stoner's convention \cite{st}
\[
 \rho(F,H)=\sup_{0<t(F,W)<1}
 \frac{\log t(H,W)}{\log t(F,W)} .
\]
A zero numerator density gives $+\infty$. Thus a proposed upper bound $c$ asserts $t(H,W)\ge t(F,W)^c$. In the notation of \cite{brrw} the arguments are reversed, $\rho(F,H)=C(H,F)$.

Stoner \cite[Theorem 5.3]{st} computed this parameter for complete bipartite pairs outside a remaining range. Write
\[
 F=K_{a,b},\quad H=K_{c,d},\quad
 n=a+b,\quad N=c+d,\quad A=ab,\quad B=cd.
\]
In the range $c\ge a\ge b\ge d>1$ and $N\ge n$, Conjecture 5.4 of \cite{st} proposes
\begin{equation}\label{proposed}
 \rho(F,H)=\max\left\{\frac BA,\frac{N-1}{n-1}\right\}.
\end{equation}
The two terms come from a constant graphon and a union of equally sized disjoint cliques. Allowing cliques to overlap changes the answer.

\begin{thm}\label{main}
Under the above assumptions put $u=(A-1)/(n-2)$ and $w=(B-1)/(N-2)$. Then
\begin{equation}\label{bound}
 \max\left\{\frac BA,\frac{B}{1+(n-2)w}\right\}
 \le \rho(F,H)\le\frac{c}{n-d}.
\end{equation}
If $N>n$ and $u\ge w$, the value of $\rho(F,H)$ is strictly larger than the right side of \eqref{proposed}, including when $u=w$.
\end{thm}

In particular all cases with $N>n$ in which the second term of \eqref{proposed} is at least the first are counterexamples. Indeed $A\ge B(n-1)/(N-1)>1+(n-2)w$, where the strict inequality follows from $w>1$. The theorem also reaches cases where the edge ratio is strictly larger. Examples include $K_{4,4}$ and $K_{7,3}$, for which $u=w=5/2$. An infinite family in the strict range consists of $K_{k,k}$ and $K_{2k-1,2}$, $k\ge3$, since $u=(k+1)/2$ and $w<2$.

\subsection*{A structural application}
Following Conlon and Lee \cite{cl}, say that $H$ dominates $F$ if $t(H,W)^{1/e(H)}\ge t(F,W)^{1/e(F)}$ for every $W$. A graph is dominating if it dominates every nonempty edge subgraph. For an edge set we always use just its incident vertices. For $1<r<2$ put
\[
 D_r(H)=\max_{\varnothing\ne J\subseteq H}\frac{e(J)}{v(J)-r}.
\]
Here and below a nonempty subgraph means one with an edge. Let $\cM_r(H)$ be the inclusion-maximal maximizers.

\begin{thm}\label{structure}
If $H$ is dominating, then for every $1<r<2$ the members of $\cM_r(H)$ are pairwise isomorphic and their edges partition $E(H)$. Distinct members have at most one vertex in common. If $r<s<2$, each member at $s$ lies in a member at $r$.
\end{thm}

Conlon and Lee \cite[Proposition 2.1]{cl} prove that domination implies an inequality of 1-densities for connected graphs. Theorem~\ref{structure} gives a family of necessary conditions involving subgraphs with a shifted denominator. We exhibit cubic bipartite graphs satisfying the 1-density condition but failing this test.

\subsection*{The construction in context}
The set-intersection rule is classical. Clique covers were used to analyze subgraphs of random intersection graphs by Karo\'nski, Scheinerman and Singer-Cohen \cite{kss} and by Rybarczyk and Stark \cite{rs}. Blekherman, Raymond, Razborov and Wei \cite[Section 4]{brrw} used a union of cliques on lines of a projective plane for cycle domination. Our use of an intersection model depends on the coefficient of the leading term as well as its exponent. In particular a separate copy of an arbitrary graphon in each attribute lets the coefficient distinguish nonisomorphic maximizing subgraphs.

\section{A finite counterexample}\label{finite}
Take $G$ to be the line graph of the complete graph on $s=256$ vertices, with no loops. Put $M=\binom{s}{2}=32640$. A map of $K_{3,3}$ can use six distinct edges of a star. Its centre is unique, so
\[
 \homn(K_{3,3},G)\ge X=s\prod_{i=1}^6(s-i)=66335904391680000 .
\]
For $K_{5,2}$ expose the ordered images of the side of size two. If they are equal, intersect in one point, or are disjoint, the common neighbourhood has size $2(s-2)$, $s-2$, or $4$, respectively. In the middle case there are $s-3$ other edges at the intersection point and one edge joining the two remaining endpoints. Consequently
\begin{align*}
 \homn(K_{5,2},G)=Y
 &=M\left((2(s-2))^5+2(s-2)(s-2)^5+\binom{s-2}{2}4^5\right)\\
 &=18634275756166594560 .
\end{align*}
Direct integer comparison gives $100 X^6>116 M Y^5$. In particular
\[
 t(K_{5,2},G)^5<t(K_{3,3},G)^6,
\]
contradicting \eqref{proposed}. The reason for the strict inequality is visible without large integers. With $s$ variable the same formulas give $X\sim s^7$, $Y\sim s^8$ and $M\sim s^2/2$, so $X^6/(MY^5)\to2$. The lower bound $50/41$ below uses a different sequence of hosts.

\section{The leading term of an intersection model}
Fix $0<r<2$, $\lambda>0$ and a graphon $U$ bounded below by a positive constant. For $0<p<1$ take $L=\lfloor\lambda p^{-r}\rfloor$ attributes. A random point carries independent Bernoulli variables $I_j$ of mean $p$ and independent uniform labels $Z_j$ for $1\le j\le L$, all mutually independent. Define
\[
 W_p(x,y)=1-\prod_{j=1}^L
 \big(1-I_j(x)I_j(y)U(Z_j(x),Z_j(y))\big).
\]
This probability-space representation is equivalent to a graphon on the unit interval. When $U=1$, adjacency means sharing at least one attribute.

For a partition $\pi$ of $E(F)$ into nonempty sets $S$, write $F[S]$ for the edge subgraph of $S$, and put
\[
 c_r(\pi)=\sum_{S\in\pi}(v(F[S])-r),\qquad
 \tau_r(F)=\min_{\pi} c_r(\pi).
\]
Denote the set of minimizers by $\cP_r(F)$.
\begin{thm}\label{expansion}
For every fixed $F$,
\begin{equation}\label{exp}
 t(F,W_p)=p^{\tau_r(F)}
 \left(\sum_{\pi\in\cP_r(F)}
 \lambda^{|\pi|}\prod_{S\in\pi}t(F[S],U)+o(1)\right)
 \qquad(p\downarrow0).
\end{equation}
\end{thm}
\begin{proof}
Sample independent points for the vertices of $F$. For each edge and attribute toss a separate coin with conditional success probability $U$ at the two labels. An edge is witnessed by that attribute if both incidence variables are one and the coin succeeds. The probability every edge has a witness is exactly $t(F,W_p)$.

A certificate chooses one witnessing attribute per edge. Its fibres form a partition $\pi$. For a fixed assignment of distinct attributes to its parts the probability is
\[
 p^{\sum_{S\in\pi}v(F[S])}\prod_{S\in\pi}t(F[S],U)
\]
by independence across attributes. There are $(L)_{|\pi|}$ assignments, with $(L)_j=L(L-1)\cdots(L-j+1)$. Thus the expected number of certificates has the leading term in \eqref{exp}.

To justify the coefficient, first note that any two parts of a minimizing partition meet in at most one vertex. Otherwise merging saves at least $2-r>0$. Fix a certificate of minimizing type and condition on its success. For an edge to have a second witness among the used attributes, at least one previously unrequired incidence must occur, with probability $p$. Indeed both endpoints cannot lie in another part. The unused attributes contribute probability at most $Lp^2$ per edge. A union bound gives conditional probability $O_F(p+Lp^2)=o(1)$ of any ambiguity. The expected number of successful minimizing certificates that are the unique certificate therefore has the same leading term. This gives the matching lower bound.
\end{proof}

All tests below can also be implemented on finite simple hosts. For fixed $W$, sampling independent vertex labels followed by conditionally independent edges gives convergence in probability of any finite list of densities. Collisions have proportion $O(1/n)$, and placements with disjoint images are independent, so a second moment estimate suffices. In particular every strict violation persists on some finite graph.

\section{Two-density and complete bipartite graphs}
For $v(J)\ge3$ put $d_2(J)=(e(J)-1)/(v(J)-2)$ and let $m_2(F)$ be the maximum of $d_2(J)$ over such subgraphs of $F$, with value zero for a single edge. Call $F$ strictly 2-balanced if $d_2(F)>d_2(J)$ for all proper such subgraphs. We first record a necessary condition which needs no balance hypothesis.

\begin{prop}\label{monotone}
If $H$ dominates $F$ and $m_2(F)>1$, then $m_2(H)\ge m_2(F)$. If $F$ and $H$ are strictly 2-balanced with the same 2-density greater than one, domination in either direction requires that their orders and sizes coincide.
\end{prop}
\begin{proof}
Use $U=1$ and write $z=1/(2-r)>1$. In units of $2-r$ the cost of a part $J$ is
\[
                 1+z(v(J)-2).
\]
It improves on its singletons precisely when $d_2(J)>z$. If $\max(1,m_2(H))<z<m_2(F)$, the cost per edge on $H$ is one in these units and on $F$ it is smaller, contradicting domination by \eqref{exp}.

For the second assertion set $z$ equal to the common 2-density. For either graph $J$ the only minimizing partitions are the singletons and the one-part partition, by strict balance. Its normalized density is
\[
 t(J,W_p)^{1/e(J)}
 =p^{2-r}\left((\lambda^{e(J)}+\lambda)^{1/e(J)}+o(1)\right).
\]
At $\lambda=1$ the smaller size has the larger coefficient. As $\lambda\downarrow0$, the coefficient is asymptotic to $\lambda^{1/e(J)}$, reversing the ordering for unequal sizes. Choosing a fixed suitable $\lambda$ before sending $p$ to zero rules out both directions. Equal sizes force equal orders.
\end{proof}

For a 2-balanced graph $J$ (allowing equality with proper subgraphs) of 2-density $u>1$ we have
\begin{equation}\label{two}
 \frac{\tau_r(J)}{2-r}=\min\{e(J),\,1+z(v(J)-2)\}.
\end{equation}
Indeed each part $S$ costs at least $1+(z/u)(|S|-1)$ in the scaled units, including singletons. Summing and minimizing over the number of parts yields the formula, since both endpoints are feasible. Every $K_{a,b}$ with $a,b\ge2$ is strictly 2-balanced. On $i,j$ incident vertices in the two classes, the density is at most $(ij-1)/(i+j-2)$. This is one if one class has size one, and strictly increasing separately for $i,j\ge2$.

\begin{proof}[Proof of Theorem~\ref{main}]
Put $z=w$ in \eqref{two}. Taking the ratio of logarithms gives
\[
 \rho(F,H)\ge\frac{B}{\min\{A,1+(n-2)w\}}.
\]
For $N>n$ we have
\[
 \frac{B}{1+(n-2)w}-\frac{N-1}{n-1}
 =\frac{(N-n)(w-1)}{(1+(n-2)w)(n-1)}>0.
\]
If $u>w$ the new term also strictly exceeds $B/A$. If $u=w$, then $B>A$ and Proposition~\ref{monotone} rules out $t(H)^{1/B}\ge t(F)^{1/A}$, giving strictness at the boundary.

For the upper bound, Stoner's fixed-order comparison \cite[Lemma 5.1]{st} gives $t(K_{n-d,d})\ge t(K_{a,b})$. For completeness, the logarithms at fixed order are convex in the first part size. Expose the core $K_{i-1,j-1}$ and use Cauchy--Schwarz on the two common neighbourhood measures for the two missing vertices. Their product counts the extension with the edge between those vertices omitted. This gives
\[
 t(K_{i,j})^2\le t(K_{i+1,j-1})t(K_{i-1,j+1}).
\]
Symmetry gives the stated comparison, first for positive kernels and then by continuity. Finally $t(K_{k,d})$ is the $k$th moment of the common neighbourhood measure of $d$ random points. Monotonicity of probability space norms and $c\ge n-d$ give the result.
\end{proof}

For $K_{3,3}$ and $K_{5,2}$ this leaves the interval
\[
             \frac{50}{41}\le\rho(K_{3,3},K_{5,2})\le\frac54 .
\]
The lower bound is asymptotically sharp in a uniform regime. If $d=o(n)$ and $N\ge n$ in Theorem~\ref{main}, then $\rho(F,H)=(1+o(1))N/n$. Indeed the lower bound $(N-1)/(n-1)$ follows from disjoint equal cliques, and the upper bound is $(N-d)/(n-d)$. For fixed $d$ the two bounds in \eqref{bound} also give explicit finite estimates.

\section{Maximizing subgraphs of dominating graphs}
Fix $1<r<2$ and write $D=D_r(H)$. Every part of every partition of $E(H)$ has cost at least its size divided by $D$. Thus
\begin{equation}\label{min}
 \tau_r(H)\ge e(H)/D
\end{equation}
with equality precisely when a partition into maximizers exists. For any maximizer $J$ the one-part partition already gives $\tau_r(J)=e(J)/D$. If $H$ is dominating then \eqref{exp} with $U=1$ gives the reverse inequality in \eqref{min} by comparing $H$ to $J$.

The next observations concern an arbitrary graph. Every maximizer is induced on its incident vertices, since an omitted edge would improve the ratio. Two maximizers sharing $k\ge2$ vertices share at most $D(k-r)$ edges, even when some shared vertices are isolated in the intersection. Hence their union has at least $D(v(\mathrm{union})-r)$ edges. The union is again a maximizer, so distinct maximal maximizers meet in at most one vertex.

There is also a nesting property. For $1<r<s<2$ we have $D_s(H)>D_r(H)$ by evaluating at an $r$-maximizer. Let $A$ be a maximal $r$-maximizer and $B$ an $s$-maximizer sharing $k\ge2$ vertices with $A$. Adding $B$ to $A$ contributes at least
\[
 e(B)-D_s(H)(k-s)=D_s(H)(v(B)-k)
\]
edges. If $v(B)>k$ this contradicts the optimality of $A$. Otherwise inducedness of $A$ implies $B\subseteq A$.

\begin{proof}[Proof of Theorem~\ref{structure}]
By equality in \eqref{min}, a dominating graph has a partition into maximizers. Each lies in a maximal one. The maximal ones therefore partition the edges, and the nesting assertion follows from the preceding paragraph by considering any edge of an $s$-maximizer.

It remains to distinguish the shapes of these pieces. First take a parameter $r$ at which maximizers all have the same numbers of vertices and edges. This excludes at most finitely many parameters, since two different pairs $(v,e)$ have equal $e/(v-r)$ at most once. Write $J_1,\ldots,J_k$ for the maximal pieces. Each maximizer is maximal, and the partition is unique. On each $J_i$ the one-part partition is likewise the unique minimum.

Apply \eqref{exp} at $\lambda=1$ with arbitrary $U$ bounded away from zero. The inequality comparing $H$ to $J_i$ has equal powers of $p$ on both sides. Since $e(H)=k e(J_i)$ we obtain
\[
 \left(\prod_{j=1}^k t(J_j,U)\right)^{1/k}\ge t(J_i,U)
 \qquad(1\le i\le k).
\]
A geometric mean cannot exceed the largest term. Thus all densities are equal, also for arbitrary $U$ by approximation.

For clarity, this identifies the graphs up to isomorphism. Use $v(J_i)$ labelled parts with variable masses and arbitrary constant cross weights, setting all remaining entries to zero. Vary positive masses with sum less than one, leaving the rest isolated. The coefficient of the product of the masses, each to the first power, counts weighted bijections to the parts. Equality of these polynomials forces the same labelled edge monomials, hence isomorphism.

Finally, at an exceptional $r$, perturb slightly to the left. Only maximizers at $r$ can maximize after a sufficiently small perturbation, by finiteness. Among these, a graph with $v$ vertices has ratio $D(v-r)/(v-r+\epsilon)$ at $r-\epsilon$, strictly increasing in $v$. Thus the maximizing subgraphs at the perturbed parameter are exactly the largest-order maximizers at $r$. They partition all edges and are isomorphic by the generic case. As each is maximal at $r$ and distinct maximal pieces cannot share an edge, this accounts for every maximal piece at $r$.
\end{proof}

\begin{cor}\label{dense}
Let $H$ be dominating with $m=m_2(H)>1$. The inclusion-maximal subgraphs of 2-density $m$ partition its edges into isomorphic copies, meeting pairwise in at most one vertex.
\end{cor}
\begin{proof}
Take $r=2-1/m$. The inequalities $e(J)-1\le m(v(J)-2)$ say exactly that $e(J)/(v(J)-r)\le m$, with equality also for a single edge. There exists a maximizing graph of order at least three. Theorem~\ref{structure} then excludes single edges as maximal pieces and gives the assertion.
\end{proof}

\section{Cubic examples and limitations}
\begin{prop}
There are infinitely many 3-edge-connected cubic bipartite graphs which are strictly 1-balanced but are not dominating.
\end{prop}
\begin{proof}
Let $k\ge9$ be odd. Take a cycle on $2(k-2)$ vertices with the matching of opposite vertices. The graph is cubic and bipartite since $k-2$ is odd. Every nontrivial cut crosses at least two cycle edges. If exactly two, one side is a proper cyclic interval and the shorter interval contains at most half the vertices, so a matching edge also crosses.

Replace one vertex by a copy of $K_{2,3}$, joining its three degree-two vertices bijectively to the former neighbours. This preserves bipartiteness and cubicity. It also preserves 3-edge-connectivity. A cut not splitting the inserted copy contracts to a cut of the original graph. A cut splitting it crosses at least two internal edges. If there were just two crossing edges in total, the outside would have to be monochromatic under the cut, since the original cycle minus the removed vertex is connected. All three attachment vertices would then be on that same side. Separating any remaining vertex costs at least three edges, a contradiction.

The resulting graph $H$ has $2k$ vertices and $3k$ edges. On $s<2k$ vertices it spans at most $3(s-1)/2$ edges by the cut bound. Thus it is strictly 1-balanced, since $3k/(2k-1)>3/2$. For $s\ge5$ the proper subgraphs have 2-density at most
\[
 \frac{3(s-1)/2-1}{s-2}=\frac32+\frac{1}{2(s-2)}\le\frac53,
\]
with equality possible only at $s=5$. At orders three and four use bipartiteness to obtain a bound of $3/2$. The whole graph has 2-density $3/2+1/(k-1)<5/3$. The inserted $K_{2,3}$ attains $5/3$, and all maximizers have six edges. They cannot partition $3k$ edges since $k$ is odd. Corollary~\ref{dense} applies.
\end{proof}

The examples separate the new obstruction from the 1-density test alone. We do not assert sufficiency of the decomposition conditions. Theorem~\ref{main} resolves the proposed universal identity negatively, but does not determine the exact exponent throughout the remaining complete bipartite range. In particular the two endpoints displayed for $K_{3,3}$ and $K_{5,2}$ are bounds.

\end{document}